\documentclass[12pt]{article}
\usepackage[letterpaper,textwidth=5.84in,textheight=8.12in,top=1.38in,headheight=16pt,headsep=22pt,footskip=32pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor}
\definecolor{ink}{HTML}{18314B}
\definecolor{accent}{HTML}{196356}
\usepackage[linkcolor=accent,citecolor=accent,urlcolor=accent,colorlinks=true]{hyperref}
\hypersetup{pdftitle={Divisible cuts in a random tree},pdfauthor={Jaden Wong},pdfsubject={Exact counts and a Poisson limit for the smaller sides}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newcommand{\lead}[1]{\par\medskip\noindent\textcolor{accent}{\textbf{#1}}\enspace}

\newcommand{\floor}[1]{\left\lfloor#1\right\rfloor}

\newcommand{\E}{\mathbb E}

\selectfont
\begin{document}
\thispagestyle{plain}
\noindent{\color{accent}\small\scshape Combinatorial probability}\par
\vspace{.8em}
\noindent{\color{ink}\huge\bfseries Divisible cuts in a random tree\par}
\vspace{.55em}
\noindent{\Large Exact counts and a Poisson limit for the smaller sides\par}
\vspace{.9em}
\noindent Contributed by Jaden Wong \hfill {\small MSC 2020 \enspace 05C80}\par
\vspace{.6em}
{\color{accent}\hrule height 1pt}

\begin{abstract}
Choose a uniform labelled tree of order $n$ and a divisor $k$ of $n$. Record each edge whose removal gives two orders divisible by $k$, marking it by the smaller order in units of $k$. We give an exact convolution formula for factorial moments and a total variation estimate for the entire collection of marks. When $n/k^{3/2}$ stays bounded, the error in replacing the counts by independent Poisson variables of means $n/(\sqrt{2\pi}(kj)^{3/2})$ at marks $j$ is of order at most $\sqrt{k/n}+1/k$. At the critical scale the simultaneous deletion of all recorded edges typically leaves one central component with disjoint branches. The size lost from the center, in units of $k$, has a compound Poisson limit of infinite mean.
\end{abstract}

\section{An edge statistic with an arithmetic constraint}

A tree on twelve vertices can sometimes be broken into four connected triples by deleting three edges. A path admits such a partition. A star does not even admit a first cut leaving two multiples of three. Intermediate possibilities are easy to construct by joining stars of orders divisible by three at their centers. How many cuts can be made in a typical labelled tree, and how much of the tree do they remove from its largest piece?

Take $T$ uniformly from the $n^{n-2}$ trees on $[n]$. Throughout, $n=km$ with $k\ge2$ and $m\ge1$ integers. An edge is \emph{good} if both sides after deletion have orders divisible by $k$. The mark $j(e)$ of a good edge is the smaller order divided by $k$. A tie gives one mark, counted once. Write
\[
 X_j=\#\{e:e\text{ good},\ j(e)=j\},\qquad
 \Xi=(X_j)_{j\ge1},\qquad Y=\sum_j X_j.
\]
We extend the vector by zeros past $\floor{m/2}$. Repeated marks are retained. For example, a path of order twelve with $k=3$ gives marks $1,2,1$. Simultaneous cutting produces four triples. The middle mark describes a union of two triples on either side. A list of component sizes alone need not tell us the marks.

Put
\[
 \lambda=\frac{n}{\sqrt{2\pi}\,k^{3/2}},\qquad
 Z=\sum_{j\ge1}j^{-3/2},\qquad
 \nu_j=\lambda j^{-3/2},\qquad \theta=\lambda Z.
\]
Write $\Pi_\nu$ for the law of independent Poisson variables of means $\nu_j$. Its total count is finite almost surely since $\theta<\infty$. Total variation is the supremum of probability differences in absolute value over events, equivalently half the sum of absolute differences on our countable configuration space.

\begin{thm}\label{main}
For every finite $L$ there is $C_L$ such that whenever $\lambda\le L$,
\[
 d_{\rm TV}(\mathcal L(\Xi),\Pi_\nu)
 \le C_L(m^{-1/2}+k^{-1}).
\]
With probability at least $1-C_L(m^{-1/2}+k^{-1})$, deleting all good edges produces a component of order greater than $n/2$ to which all the others were directly attached.
\end{thm}

For a single component the attachment condition is vacuous. The estimate is intended for $m$ and $k$ both large. At $k$ comparable with $n^{2/3}$ it treats the number of cuts and the entire list of severed branch sizes at once. In particular no truncation of the marks needs to be chosen by the user of the estimate.

\lead{Related counting problems.}
Choosing a root orients every edge towards a fringe subtree on the side away from the root. Cai and Devroye \cite{cai} study large fringe and non-fringe subtrees in conditioned Galton--Watson trees, including Poisson approximation for counts at a prescribed size. A uniform rooted labelled tree has the relevant Poisson offspring representation. Indeed the weights of ordered trees with child counts $d_v$ are proportional to $\prod_v1/d_v!$ after conditioning. Uniform labelling and forgetting child order cancel these factors by the $\prod_v d_v!$ orderings of the labelled children.

Here a whole progression of sizes is tested, and we take the smaller side regardless of the choice of root. We work directly with the unrooted tree. The component weights below are the Borel weights familiar from cutting Cayley trees, as in Marzouk \cite{marzouk}. The extra issue for the marked law is to control the difference between sizes of components and sizes of sides. We retain the random tree joining the components until this difference has been estimated.

\section{Simultaneous cuts}

\begin{lem}\label{sim}
For a set $S$ of edges of $T$, every component of $T\setminus S$ has order divisible by $k$ if and only if $S$ consists of good edges.
\end{lem}
\begin{proof}
If all component orders are multiples of $k$, either side of any edge of $S$ is a union of these components. Conversely contract the components and give each resulting vertex the weight of the component. The quotient is a tree. Root it at any vertex. The total below each nonroot vertex, including that vertex, is divisible by $k$ by goodness of its parent edge. The corresponding total for the root is $n$. Subtracting the totals below the children from the total below a vertex gives its weight. This proves divisibility at every vertex.
\end{proof}

Consequently $Y$ is the maximum possible number of simultaneous deletions leaving divisible components. The maximizing set is unique, and the number of admissible choices of $r$ edges is $\binom Yr$. In particular $Y\le m-1$. There is also a linear time way to find the marks. Root the original tree, sum subtree orders from the leaves upwards, and test the order $a$ below each nonroot vertex for divisibility. For a success record $\min(a,n-a)/k$. Every edge is processed once and no update after a success is required.

\lead{A distinction concerning conditioning.}
A count of trees with one distinguished admissible set of $r$ edges weights a tree by $\binom Yr$. It gives no direct conditional uniformity for a tree known to have exactly $r$ good edges. We first use distinguished sets to compute moments, then remove this weighting by inversion. For the geometry assertion an upper bound will let us skip the inversion.

\section{Counting the components and their connections}

Fix $r\ge1$ and put $b=r+1$. Temporarily order the components by indices $0,\ldots,r$. For an ordered vector of positive multiples $a_i$ of $k$ summing to $n$, consider triples consisting of the tree, the distinguished set $S$ of $r$ good edges and an ordering of the resulting components with orders $a_i$.

\begin{prop}\label{count}
The number of such triples is
\begin{equation}\label{triples}
 n!\,n^{b-2}\prod_{i=0}^r\frac{a_i^{a_i-1}}{a_i!}.
\end{equation}
Conditionally on the ordered sizes under this counting measure, the Pr\"ufer word of the quotient has $b-2$ independent letters with probabilities $a_i/n$.
\end{prop}
\begin{proof}
Distribute the labels in $n!/\prod_i a_i!$ ways and choose a tree in each component in $\prod_i a_i^{a_i-2}$ ways. For a specified quotient tree $H$ we have $\prod_i a_i^{\deg_H(i)}$ endpoint choices for the connecting edges. Repeated use of an endpoint is allowed. The joined graph is connected with $n-1$ edges, and Lemma~\ref{sim} ensures admissibility. Cutting and contracting recover the data uniquely.

For completeness the Pr\"ufer encoding repeatedly deletes the least leaf, recording its neighbor until two vertices remain. The inverse takes the least remaining vertex absent from the unread word, joins it to the next letter and deletes it, finally joining the two survivors. Each vertex occurs its degree minus one times. This gives both the tree count used internally and the weighted sum
\[
 \sum_H\prod_i a_i^{\deg_H(i)}
 =\left(\prod_i a_i\right)\left(\sum_i a_i\right)^{b-2}.
\]
After normalization each letter contributes its own factor $a_i/n$. This also covers two components with an empty word.
\end{proof}

Define $p_a=e^{-a}a^{a-1}/a!$ for positive integers and zero otherwise. Let $p^{[k]}_a=p_a\mathbf 1_{\{k\mid a\}}$ without renormalizing. Write $*$ for discrete convolution and $(y)_r=y(y-1)\cdots(y-r+1)$ with $(y)_0=1$.

\begin{cor}\label{moment}
For every $r\ge0$,
\begin{equation}\label{factor}
 \E(Y)_r=\frac{n^r}{r+1}
 \frac{(p^{[k]})^{*(r+1)}(n)}{p_n}.
\end{equation}
\end{cor}
\begin{proof}
Sum \eqref{triples} over ordered sizes. Each distinguished set appears $b!$ times even when sizes repeat, since its vertex sets are distinct. Divide by $b!n^{n-2}$ and multiply by $r!$ to order the selected edges. The exponential factors in the ratio cancel because the sizes sum to $n$. The case $r=0$ follows directly.
\end{proof}

Two useful checks come from opposite ends of the moment sequence. For $r=1$ the mean is
\[
 \E Y=\frac{1}{2n^{n-2}}\sum_{j=1}^{m-1}
 \binom n{kj}(kj)^{kj-1}(n-kj)^{n-kj-1}.
\]
The factor two accounts for both orders of the two vertex sets, including equal sizes. For $m\ge2$ the last possible cut count requires all pieces to have size $k$, giving
\[
 \Pr(Y=m-1)=\frac{n!\,n^{m-2}}{m!\,n^{n-2}}
 \left(\frac{k^{k-1}}{k!}\right)^m.
\]
In this last event there is just one distinguished set of the maximum size. The quotient is a uniform tree on the ordered components by Proposition~\ref{count}. It can have long paths even though the typical critical configuration will be a star.

\section{An integer computation of the law}

For exact evaluation avoid exponentials and probability rounding. Put $A_0(0)=1$, $A_0(j)=0$ for $j>0$, and recursively set
\[
 A_b(j)=\sum_{\ell=1}^{j-b+1}
 \binom{kj}{k\ell}(k\ell)^{k\ell-1} A_{b-1}(j-\ell).
\]
An empty sum is zero. This counts ordered rooted trees on disjoint blocks partitioning $kj$ labels, each block having size divisible by $k$. The first block takes $k\ell$ labels and its root is distinguished. The remaining labels support the last $b-1$ blocks. These auxiliary roots supply the factors $a_i$ in the weighted tree sum.

Let $B_r$ be the sum of $\binom Yr$ over all labelled trees. Then $B_0=n^{n-2}$ and $B_r=n^{r-1}A_{r+1}(m)/(r+1)!$ for $1\le r<m$. If $N_s$ counts trees with exactly $s$ good edges, then
\[
 N_s=\sum_{r=s}^{m-1}(-1)^{r-s}\binom rs B_r .
\]
This follows by equating coefficients of $z^s$ in the sum of $z^Y=(1+(z-1))^Y$ over the trees. The recurrence takes $O(m^3)$ summands and two rows of $m+1$ integers suffice in addition to the output and moments. This count treats binomial coefficients and powers as available inputs. Integer lengths grow with $n$ and substantial cancellation can occur in the final inversion.

\begin{center}
\begin{tabular}{rr|rrrr}
\toprule
$n$&$k$&$N_0$&$N_1$&$N_2$&$N_3$\\
\midrule
6&2&96&480&720&0\\
8&2&5888&41216&107520&107520\\
9&3&741393&2204496&1837080&0\\
12&3&4038243012&17140035132&26189412480&14549673600\\
\bottomrule
\end{tabular}
\end{center}
In the first row $B_1=1920$ and $B_2=720$. Subtracting twice the latter from the former recovers the 480 trees admitting precisely one cut. The table counts trees, so probabilities require division by the row sum.

\section{From ordered components to marked edges}

For $r\ge1$ define the factorial measure $\alpha_r$ on positive integer tuples by taking the expected counting measure of the marks of every ordered selection of $r$ distinct good edges. Its total mass is \eqref{factor}. For measures on tuples write $\|\cdot\|_1$ for the sum of absolute masses. Our estimate before inversion is uniform in the order $r$.

\begin{thm}\label{bound}
There is an absolute constant $C$ such that
\[
 \|\alpha_r-\nu^{\otimes r}\|_1
 \le C(r+1)^3\theta^r(m^{-1/2}+k^{-1})
 \qquad(r\ge1).
\]
Here $\nu$ is the finite measure with atoms $\nu_j$. No bound on $\lambda$ is required in this estimate.
\end{thm}

\lead{Distinguishing a largest component.}
Regard the summands in \eqref{factor} as masses on ordered component sizes. Given sizes, sample the quotient by Proposition~\ref{count} and order its edges uniformly. Computing each smaller side by summing weights on both sides of the quotient edge gives exactly $\alpha_r$. This construction follows from the count with arbitrary component order and the $r!$ choices of edge order.

Choose one largest component uniformly among ties and move it to position zero, ordering the others uniformly at random. Write $j_1,\ldots,j_r$ for the remaining sizes divided by $k$, and $J=\sum_i j_i$. Let $\omega$ be zero when $m-J<\max_i j_i$, and otherwise put
\[
 \omega=\frac{1}{1+\#\{i:j_i=m-J\}}.
\]
The mass of the resulting ordered tuple, denoted by $\beta_r$, is zero when $\omega=0$ and otherwise equals
\begin{equation}\label{beta}
 \beta_r(\boldsymbol j)=
 \omega\frac{p_{k(m-J)}}{p_n}\prod_{i=1}^r w_{j_i},
 \qquad w_j=n p_{kj}.
\end{equation}
Indeed, by symmetry we can insist that index zero be chosen as the largest and multiply by $r+1$. Its selection probability for the specified sizes is $\omega$. This cancels the denominator $r+1$ in \eqref{factor}. Random ordering of the other components preserves their exchangeable law. This argument uses component indices throughout, hence also counts tuples containing repeated sizes.

\lead{Coupling the two orders.}
On $J<m/2$ the distinguished component is unique and larger than half the tree. The quotient is a star centered there exactly when its word contains only that letter. The probability of failure given the sizes is
\[
 1-(1-J/m)^{r-1}\le (r-1)J/m.
\]
On success order the selected edges by their leaf components in the sampled order. This edge order is uniform conditional on the underlying unordered cut configuration because the ordering of the leaves was uniform and the star event is invariant under it. Each mark then equals the corresponding $j_i$. On failure or on $J\ge m/2$ use a fresh uniform edge order. Thus the error in the coupling is controlled by the mass of these two exceptional events. The argument includes $r=1$, for which the word is empty.

For an example of the need to keep the quotient, take component orders in units of $k$ equal to $7,2,1$. The star centered at the seven gives marks $2,1$. A path from seven through two to one gives $3,1$. Their common largest block does not determine the observations. The probability that the middle vertex is the seven equals $7/10$ by the single letter of the word.

\section{Uniform bounds on the exceptional mass}

We give details of the estimates because an uncontrolled dependence on $r$ would obstruct inversion. All constants in this section are absolute and may increase between inequalities. Stirling's formula with remainder gives
\[
 p_a=(2\pi)^{-1/2}a^{-3/2}e^{-\epsilon_a},
 \qquad 0<\epsilon_a\le1/(12a).
\]
For the bound, the error in the logarithmic Stirling formula tends to zero and its successive difference is
$(a+1/2)\log(1+1/a)-1$. With $x=1/(2a+1)$ this difference is $\sum_{h\ge1} x^{2h}/(2h+1)$, positive and at most $x^2/(3(1-x^2))=1/(12a(a+1))$. Summation gives the stated remainder.

Consequently $w_j\le\nu_j$ and
\[
 0\le 1-\prod_i(w_{j_i}/\nu_{j_i})\le r/(12k).
\]
On the support of \eqref{beta} put $R=p_{k(m-J)}/p_n$. For $J<m/2$,
\[
 R=(1-J/m)^{-3/2}\exp(\epsilon_n-\epsilon_{n-kJ}),
 \quad |R-1|\le C(J/m+1/n).
\]
This uses bounded derivative on $[0,1/2]$ for the power factor. On the full support the largest component has size at least $n/(r+1)$ and therefore $R\le C(r+1)^{3/2}$. We can use this last bound even when there are many ties.

Let $U$ have probabilities $j^{-3/2}/Z$. Splitting the sum at $m$ and bounding both parts by integrals gives
\[
 \E\min(1,U/m)
 =\frac{1}{Z}\left(\frac1m\sum_{j\le m}j^{-1/2}
                   +\sum_{j>m}j^{-3/2}\right)
 \le \frac4{Z\sqrt m}.
\]
Under $\nu^{\otimes r}/\theta^r$ the coordinates are independent copies of $U$. Subadditivity of $x\mapsto\min(1,x)$ gives
\begin{equation}\label{tail}
 \int\min(1,J/m)\,d\nu^{\otimes r}
 \le C r\theta^r/\sqrt m .
\end{equation}
In particular the mass of $J\ge m/2$ is at most twice this bound. This truncation is essential since $\E U$ is infinite.

\begin{proof}[Proof of Theorem~\ref{bound}]
On $J<m/2$ the weight $\omega$ equals one. Relative to $\nu^{\otimes r}$ the absolute density difference for $\beta_r$ is bounded by $C(J/m+1/n+r/k)$. On the complementary set it is at most $1+C(r+1)^{3/2}$, including points outside the support. Integration using \eqref{tail} gives
\[
 \|\beta_r-\nu^{\otimes r}\|_1
 \le C\theta^r\left(\frac{(r+1)^{5/2}}{\sqrt m}+\frac r k\right).
\]
The mass $D_r$ of exceptional configurations in the coupling satisfies
\begin{align*}
 D_r&\le \int_{J<m/2}(r-1)(J/m)\,d\beta_r
           +\beta_r\{J\ge m/2\}\\
 &\le C\theta^r\left(r^2+r(r+1)^{3/2}\right)/\sqrt m .
\end{align*}
For the first term the density of $\beta_r$ relative to the product is bounded by an absolute constant there. For the second use the global ratio bound. Each disagreement contributes at most two to the absolute mass difference per unit mass, so $\|\alpha_r-\beta_r\|_1\le2D_r$. The triangle inequality proves the claim. When $r\ge m$, the actual factorial measure vanishes and the entire comparison product lies in the tail region, as the same estimates allow.
\end{proof}

\section{Inverting the marked moments}

Let $\Gamma_s$ be the subprobability measure of the list of marks in uniform random order on the event $Y=s$. Its mass is $\Pr(Y=s)$. Let $P_s$ denote projection onto the first $s$ coordinates, taking the empty tuple for $s=0$, and let $\alpha_0$ have unit mass there. We claim that
\begin{equation}\label{inverse}
 \Gamma_s=\frac1{s!}\sum_{\ell\ge0}
       \frac{(-1)^\ell}{\ell!}P_s\alpha_{s+\ell}.
\end{equation}
For a fixed tree with $y\ge s$ good edges, each ordered list of $s$ distinct edges has $(y-s)_\ell$ extensions. Its multiplier before the division by $s!$ is therefore
$\sum_{\ell=0}^{y-s}(-1)^\ell\binom{y-s}{\ell}$.
This vanishes unless $y=s$, when it equals one. Trees with fewer than $s$ good edges make no contribution. The proof treats distinct edges separately even if all their marks coincide.

Under $\Pi_\nu$ the factorial measures are $\nu^{\otimes r}$. This follows by conditioning on a Poisson total of mean $\theta$ and drawing the marks independently with law $\nu/\theta$. The resulting counts have the required independent laws by multinomial expansion on any finite partition. For this process \eqref{inverse} converges absolutely by the exponential series and gives $e^{-\theta}\nu^{\otimes s}/s!$.

\begin{proof}[Proof of Theorem~\ref{main}]
Forgetting the ordering cannot increase total variation. Projection cannot increase absolute mass norm either. Apply \eqref{inverse} to both laws, sum the differences over $s$ and group terms with $s+\ell=r$. This gives
\[
 2d_{\rm TV}(\mathcal L(\Xi),\Pi_\nu)
 \le\sum_{r\ge1}\frac{2^r}{r!}
                 \|\alpha_r-\nu^{\otimes r}\|_1 .
\]
Theorem~\ref{bound} gives the first assertion because
$\sum_{r\ge1}(2LZ)^r(r+1)^3/r!$ converges.

For the second assertion consider a tree with exactly $r\ge1$ good edges. If the asserted geometry fails, selecting all those edges produces an exceptional configuration in every one of their $r!$ orders. Indeed either the largest component is at most half the tree, or it is larger and fails to be the center of the required star. Thus the probability of failure with $Y=r$ is at most $D_r/r!$. Summing the bound for $D_r$ gives $O_L(m^{-1/2})$. A tree with no good edges already satisfies the assertion.
\end{proof}

\section{What remains after cutting}

Suppose now that $n\to\infty$ and $k/n^{2/3}\to c$ with $0<c<\infty$. Both $k$ and $m$ diverge. Put
\[
 \lambda_*=(2\pi)^{-1/2}c^{-3/2},\qquad \theta_*=\lambda_*Z.
\]
The limiting law of the vector in total variation is the independent Poisson law with intensities $\lambda_* j^{-3/2}$. To see this, couple the two Poisson vectors by adding independent Poisson counts of the intensity differences to the smaller one. The probability of any addition is at most $Z|\lambda-\lambda_*|$. In particular $Y$ converges to a Poisson variable of mean $\theta_*$. Given $Y=s$ for any fixed $s$, a uniform ordering of its marks converges to $s$ independent copies of $U$. The conditioning is legitimate since the limiting probability of each such total is positive.

Let $H$ be the order of the largest component after deleting every good edge. On the geometry event in Theorem~\ref{main} we have
\[
 (n-H)/k=\sum_{j\ge1} j X_j .
\]
Each summand measures branches attached directly to the central piece. Off that event nested sides could count the same vertices more than once. Total variation controls the image law of any function on finite configurations. We therefore obtain
\[
 \frac{n-H}{k}\ \xrightarrow{\ \rm law\ }\ \sum_{i=1}^{N}U_i ,
 \qquad N\sim{\rm Poisson}(\theta_*),
\]
where the $U_i$ are independent copies of $U$ independent of $N$. The convergence even holds in total variation. In particular $n-H=O_{\Pr}(k)$ and $H/n$ tends to one in probability. The limiting sum is finite almost surely but has infinite mean, already from the event $N=1$. Applying convergence to bounded truncations shows that $\E[(n-H)/k]$ diverges.

\lead{The largest observed side.}
If $M$ denotes the largest mark with value zero for an empty list, then for every integer $h\ge0$,
\[
 \Pr(M\le h)\longrightarrow
 \exp\left(-\lambda_*\sum_{j>h}j^{-3/2}\right).
\]
The bound on the error is uniform in $h$ by the same coupling. The limiting tail is asymptotic to $2\lambda_*/\sqrt h$ as $h\to\infty$, by integral comparison followed by expansion of the exponential. This is a tail statement for the limiting distribution. For each fixed finite tree the tail is zero past half the available mass in units of $k$.

\lead{Outside the critical scale.}
When both $k,m\to\infty$, Theorem~\ref{bound} at orders one and two gives
\[
 \E Y\sim\theta,\qquad \E(Y)_2\sim\theta^2 .
\]
If $k/n^{2/3}\to\infty$, then $\theta\to0$. Since $Y\mathbf 1_{\{Y\ge2\}}\le(Y)_2$, one has $\Pr(Y=1)\sim\theta$. If $k/n^{2/3}\to0$ then $\theta\to\infty$, and $\operatorname{Var}(Y)=o(\theta^2)$ follows by adding the mean to the second factorial moment and subtracting the squared mean. Hence $Y/\theta$ tends to one in probability. The summation used for total variation has a constant growing with $\lambda$, so this last concentration result gives no uniform Poisson approximation in the dense range.

\enlargethispage{1.5\baselineskip}
\section{Numerical checks and scope}

Along $n=m^3$, $k=m^2$, the intensity parameter is exactly $1/\sqrt{2\pi}$. The table uses integer inversion until the final division. The last row gives limiting values.
\begin{center}
\begin{tabular}{rrrrr}
\toprule
$m$&$n$&$\E Y$&$\Pr(Y=0)$&$\Pr(Y=1)$\\
\midrule
2&8&0.546875&0.453125&0.546875\\
3&27&0.725032&0.409440&0.456088\\
4&64&0.809450&0.392252&0.426801\\
5&125&0.858437&0.383071&0.412148\\
6&216&0.890394&0.377356&0.403328\\
8&512&0.929563&0.370620&0.393205\\
10&1000&0.952659&0.366777&0.387554\\
12&1728&0.967892&0.364292&0.383947\\
\midrule
$\infty$&&1.042187&0.352683&0.367561\\
\bottomrule
\end{tabular}
\end{center}
The last row uses the sum for $Z$ through $10^5$ with the remaining sum between $2/\sqrt{100001}$ and $2/\sqrt{100000}$. The gap between the finite means and the limit illustrates the effect of large marks. Even the comparison Poisson law gives positive probability to a mark larger than $m/2$. In fact the event of such a mark gives the lower bound
\[
 d_{\rm TV}(\mathcal L(\Xi),\Pi_\nu)
 \ge 1-\exp\left(-\lambda\sum_{j>m/2}j^{-3/2}\right).
\]
For $\lambda$ tending to a positive constant this is asymptotic to $2\sqrt{2}\lambda/\sqrt m$. Thus the order of the total variation bound at the critical scale is sharp for this untruncated comparison.

\enlargethispage{2\baselineskip}
\lead{Reproducibility.}
The accompanying \texttt{anc/check.py} enumerates every Pr\"ufer word for $2\le n\le7$ and each divisor $k\ge2$ of $n$, giving 20856 tree and divisor pairs. It finds good edges by individual deletions, checks the simultaneous criterion for every subset up to size $m-1$ and compares the histogram with integer inversion. It also compares the counts by unordered component sizes with \eqref{triples}, dividing out permutations of equal sizes. For $2\le k\le10$ and $2\le m\le12$ it checks the first moment and the maximal count separately. The numerical examples require only standard Python libraries.

The file \texttt{anc/Proof.lean} encodes a rooted quotient by attaching branches to a weighted piece. It verifies the equivalence between divisibility of every piece and divisibility of the total and all downward branch masses, together with elementary size comparisons. Lean 4.19.0 checked these lemmas twice. The construction of the quotient from a labelled tree, the probabilistic arguments, the enumeration and the asymptotic estimates are outside this formalization.

\lead{Provenance.}
OpenAI Codex generated the mathematics, exposition and verification files under the direction of contributor Jaden Wong. No human review is claimed.

\end{document}